\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.53,0.18,0.095}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Prescribed Hessians and Hamilton-Jacobi Selection at Degenerate Equilibria},pdfauthor={Akram Younso (project director) and OpenAI Codex}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[thm]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\osc}{\operatorname{osc}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\Law}{\operatorname{Law}}

\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\divv}{\operatorname{div}}
\newcommand{\Ebb}{\mathbb E}

\newcommand{\cD}{\mathcal D}

\newcommand{\cP}{\mathcal P}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Cone}{C^{1,1}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cT}{\mathcal T}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries WEAK KAM THEORY \quad / \quad OPTIMAL TRANSPORT}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{14pt}\noindent{\color{ink}\huge\bfseries
Prescribed Hessians and Hamilton--Jacobi\\[3pt]Selection at Degenerate Equilibria\par}
\vspace{4pt}
\noindent{\color{muted}Akram Younso \quad Project director and contact \quad
\href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}}
\par\vspace{9pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{4pt}
\noindent{\small\color{muted}OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\par\vspace{10pt}
\noindent\textbf{Abstract.}
Let $H$ be a $C^2$ Tonelli Hamiltonian on a closed manifold, with
$H(x,0)=-V(x)\le0$ and $|H_p(x,0)|^2\le C V(x)$. On the arbitrary
nonempty zero set of $V$ we characterize the continuous Hessian
fields of $C^2$ critical subsolutions by a pointwise Riccati
inequality. Any such field can be realized together with any
strict contraction of a dominated trace, with strict subsolution
inequality everywhere off the zero set. The ranks of the quadratic parts can change. Even for analytic
data the maximal Hessian field can rule out $C^3$ interpolation.

For simultaneous vanishing discount and viscosity we obtain the
uniform limit at every positive limiting ratio of discount to
viscosity. For zero limiting ratio we identify the first critical
value correction and the set of equilibria determining every
normalized limit. For every limiting ratio, including zero and
infinity, the rescaled occupation costs $\Gamma$-converge to a
weighted sum of a local curvature cost and an optimal transport
cost. The proof uses the prescribed second derivatives for one
inequality and stationary distributions of linear diffusions
for the other. We also obtain a Gaussian fluctuation law for
asymptotically optimal stationary controls, on the quotient by
the flat directions at each equilibrium.

\bigskip
\noindent{\bfseries\color{ink}A special case with no restriction on the wells}\par
\smallskip
Let $V\ge0$ be $C^2$ on the flat torus and $Z=\{V=0\}\ne\varnothing$.
Write $d_V(x,z)$ for the infimum of $\int\sqrt V\,|d\gamma|$
over curves from $x$ to $z$. The periodic solution of
\[
             h u_h+|Du_h|^2-V-h\Delta u_h=0
\]
converges uniformly to
\begin{equation*}
 \boxed{\quad u(x)=\min_{z\in Z}\left\{d_V(x,z)+
                    \tr\sqrt{\tfrac12 D^2V(z)}\right\}.\quad}
\end{equation*}
This includes continua of zeros, isolated zeros of infinite order
and mixtures with nondegenerate wells. If the Hessian vanishes
on all of $Z$, the answer is the distance to $Z$ in the indicated
cost. At a zero with both positive and zero eigenvalues, only the
positive ones contribute to the local term.
\newpage

\section{Statements}\label{sec:intro}

Let $M$ be a connected closed smooth manifold with an auxiliary
smooth Riemannian metric. Suppose $H\in C^2(T^*M)$ is superlinear
in momentum, uniformly over $M$, with $H_{pp}$ positive definite.
Use the convention
\begin{equation}\label{eq:hyp}
 V(x)=-H(x,0)\ge0,\quad Z=V^{-1}(0)\ne\varnothing,\quad
 b(x)=H_p(x,0),\qquad |b(x)|^2\le C V(x).
\end{equation}
The size condition is independent of the auxiliary metric up to
a constant. It gives $b=0$ on $Z$. There $H(x,p)\ge0$ with equality
only at zero. Thus zero is the critical level, since the constant
function is a subsolution. All points $(z,0)$ with $z\in Z$ are
equilibria. The condition allows $b$ to be of first order in
directions of positive curvature of $V$.

Let $L$ be the Legendre dual of $H$, and set
\begin{equation}\label{eq:distance}
 d(x,y)=\inf_{T,\gamma}
                 \int_0^T L(\gamma(t),-\dot\gamma(t))\,dt,
       \qquad \gamma(0)=x,\quad \gamma(T)=y .
\end{equation}
Use $T>0$ and absolutely continuous curves. The minus sign fixes
the direction of control. A function $\phi$ is dominated if
$\phi(x)-\phi(y)\le d(x,y)$ for all $x,y$. The function $d$ need
not be symmetric and different points can have zero mutual cost.

\subsection{Second derivatives at the equilibria}

For $z\in Z$ define the matrices, in any local coordinates,
\begin{equation}\label{eq:mat}
       Q_z=H_{pp}(z,0),\qquad B_z=Db(z),\qquad P_z=D^2V(z).
\end{equation}
As $DV(z)=b(z)=0$, these define tensors at $z$. Inequalities of
symmetric matrices are understood as inequalities of quadratic forms.

\begin{thm}[Interpolation of second derivatives]\label{thm:jets}
If $W\in C^2(M)$ satisfies $H(x,DW)\le0$, then $DW=0$ on $Z$
and the Hessian field $S_z=D^2W(z)$ satisfies
\begin{equation}\label{eq:ineq}
         S_z Q_z S_z+ S_z B_z+B_z^t S_z\le P_z
                              \qquad(z\in Z).
\end{equation}
Conversely, let $S$ be any continuous field of symmetric forms
on $Z$ satisfying \eqref{eq:ineq}. Given any dominated function
$\phi$, $0\le\alpha<1$ and $\epsilon>0$, there exists $W\in C^2(M)$
with
\begin{equation}\label{eq:interpolate}
 \begin{split}
     W|_Z=\alpha\phi|_Z,\qquad DW|_Z=0,\qquad D^2W|_Z=S,\\
     \|W-\alpha\phi\|_\infty<\epsilon,\qquad
                   H(x,DW(x))<0\quad(x\notin Z).
 \end{split}
\end{equation}
\end{thm}

In particular one can approximate every dominated function uniformly
by strict off-$Z$ subsolutions with the same prescribed Hessian field.
The contraction of the trace provides room for strictness along
curves joining different equilibria. The Hessian itself is prescribed
without a contraction. Section~\ref{sec:consequences} shows that
even on the circle, no prescribed modulus of continuity of the
maximal Hessian is guaranteed for $C^2$ data.

\subsection{Selection by the maximal Hessian}

Let $\cD$ be a smooth uniformly elliptic diffusion generator, written
in coordinates as
\[
       \cD u=A^{ij}(x)\partial_{ij}u+\beta^i(x)\partial_i u,
                        \qquad A=A^t>0 .
\]
There is a unique positive semidefinite solution $R_z$ of equality
in \eqref{eq:ineq}. It is continuous in $z$ and is the largest
solution of the inequality. Define
\begin{equation}\label{eq:curv}
                  a(z)=\tr(A_z R_z).
\end{equation}
We will prove these facts in Section~\ref{sec:algebra}.

Let $h>0$ tend to zero and $\lambda=\lambda_h\ge0$ tend to zero.
Use the scaling
\begin{equation}\label{eq:scaling}
          s_h=h+\lambda,\qquad \tau_h=\lambda/s_h\to\tau\in[0,1].
\end{equation}
For $f\in C^\infty(M)$ consider
\begin{equation}\label{eq:main}
        e_h(x)+H(x,Du_h)-h\cD u_h=s_h f(x).
\end{equation}
For $\lambda>0$ let $e_h(x)=\lambda u_h(x)$. At $\lambda=0$,
$e_h$ is the constant for which a solution exists and $u_h$
is defined up to an additive constant. This convention puts
the cost on the left side.

\begin{thm}[Selection]\label{thm:pde}
Under \eqref{eq:hyp} and \eqref{eq:scaling} the following hold.
\begin{enumerate}
\item If $\tau>0$, the solutions converge uniformly to
\begin{equation}\label{eq:selected}
          U_f(x)=\min_{z\in Z}
             \left\{d(x,z)+\frac{(1-\tau)a(z)+f(z)}{\tau}\right\}.
\end{equation}
\item If $\tau=0$, put
$m_f=\min_Z(a+f)$ and $Z_f=\{z\in Z:a(z)+f(z)=m_f\}$.
Then $e_h/s_h\to m_f$ uniformly. For $x_0\in M$ fixed,
$u_h-u_h(x_0)$ is precompact in the uniform topology and
each limit $u$ satisfies
\begin{equation}\label{eq:tied}
             u(x)=\min_{z\in Z_f}\{d(x,z)+u(z)\}.
\end{equation}
In particular if $d(z,z')=0$ for all $z,z'\in Z_f$, the
normalized solutions converge to $d(x,z_*)-d(x_0,z_*)$ for any
$z_*\in Z_f$.
\end{enumerate}
\end{thm}

\subsection{The cost of a distribution}

Write $\cP(M)$ for the Borel probability measures with the weak
topology. Let $\mu_h\to\mu$ in $\cP(M)$. For $\nu\in\cP(M)$ set
\begin{equation}\label{eq:functional}
 \cF_h(\nu)=\frac{1}{s_h}\inf_{\pi}
                        \int_{TM} L(x,-v)\,d\pi(x,v).
\end{equation}
The infimum uses probabilities with finite first moment, base
marginal $\nu$, and
\begin{equation}\label{eq:constraint}
  \int_{TM}\big(h\cD\psi(x)+D\psi(x)v\big)\,d\pi
                 =\lambda\int_M\psi\,d(\nu-\mu_h)
                         \qquad(\psi\in C^2(M)).
\end{equation}
An empty infimum is $+\infty$. These are the balance equations
for discounted occupation when $\lambda>0$ and for stationarity
when $\lambda=0$. Let $\cT_d(\mu,\nu)$ be the minimum integral
of $d(x,y)$ over couplings of $\mu$ and $\nu$.

\begin{thm}[Occupation costs]\label{thm:gamma}
The functionals \eqref{eq:functional} $\Gamma$-converge on
$\cP(M)$ to
\begin{equation}\label{eq:gamma}
 \boxed{\quad\cF(\nu)=
 \begin{cases}
  (1-\tau)\displaystyle\int_Z a(z)\,d\nu(z)+\tau\cT_d(\mu,\nu)
                                            &\nu(Z)=1,\\
  +\infty &\text{otherwise}.
 \end{cases}\quad}
\end{equation}
In particular the lower bound holds for every weakly convergent
sequence of base laws, and every probability on $Z$ has a recovery
sequence. Both assertions include $\lambda=0$.
\end{thm}

Theorem~\ref{thm:fluct} below gives a further conclusion at
stationarity. Equality at leading order in \eqref{eq:gamma}
determines a conditional Gaussian law at scale $\sqrt h$.
Corollary~\ref{cor:process} identifies the corresponding motion
on bounded time intervals. Corollary~\ref{cor:gibbs} gives a
momentum law and energy equipartition for Gibbs measures.
Corollary~\ref{cor:log} includes every positive power discount
for the unperturbed mechanical equation.

\smallhead{Relation to earlier questions}
The critical mechanical selection formula of Mitake, Ni and Tran
\cite{MNT} for finitely many nondegenerate wells motivates the
special case on the first page. Their Remark 4(i) asks about
degenerate wells. Theorem~\ref{thm:pde} treats arbitrary degeneracy
at the scale $h\asymp\lambda$, and gives the first correction
also for $\lambda=o(h)$. It does not assert selection among
all ties at smaller scales. Nonconvergence for the pure viscosity
problem occurs even in one dimension \cite{LTY}. At equal discount
and viscosity the drift bound in \eqref{eq:hyp} matters. In the
example of \cite{continuum}, the Hamiltonian has a nonzero drift
where $H(x,0)=0$, so that construction falls outside this theorem. Iturriaga and
S\'anchez Morgado \cite{ISM} consider finite hyperbolic Aubry sets
including periodic orbits. For $h=o(\lambda)$ and $f=0$, convergence
in greater generality is due to Wang and Zhang \cite{WZ}.

Theorem~\ref{thm:jets} concerns a different regularity issue from
the general existence of $\Cone$ critical subsolutions
\cite{Bernard11} and smooth existence under finite hyperbolicity
\cite{BernardSmooth}. Under the explicit hypothesis
\eqref{eq:hyp}, a smooth subsolution is available at the outset,
namely zero. Our task is to realize arbitrary compatible second
derivatives and a prescribed trace at once. The proof uses no
smooth stratification of $Z$.

\section{Domination and the necessary inequality}\label{sec:action}

The Legendre formula gives $L(x,-v)\ge V(x)\ge0$. At each $z\in Z$,
$L(z,0)=0$. Thus $d$ is nonnegative, finite and satisfies the
triangle inequality. Short unit-speed paths and compactness give
$d(x,y)\le C\dist(x,y)$, so $d$ is Lipschitz in the two variables
and every dominated function is Lipschitz.

\begin{lem}\label{lem:action}
A Lipschitz function $\phi$ is dominated if and only if
$H(x,D\phi(x))\le0$ almost everywhere. In this case
\begin{equation}\label{eq:grad}
                        |D\phi(x)|\le C\sqrt{V(x)}
                                  \quad\text{a.e.}
\end{equation}
At every $z\in Z$ it is differentiable with $D\phi(z)=0$.
\end{lem}
\begin{proof}
At a differentiability point, using a short curve with initial
velocity $v$ gives $-D\phi\,v\le L(x,-v)$ for every $v$, which
is the desired inequality. Conversely, in a compact subchart
mollify in coordinates. By convexity in momentum and uniform
continuity on the bounded range of gradients one obtains
$H(x,D\phi_\epsilon)\le o(1)$ there. Integrating the Legendre
inequality on each of finitely many subarcs of a given curve
and passing to the limit gives domination.

Coercivity bounds the gradients by a fixed constant. Uniform
positive definiteness of $H_{pp}$ on this compact range and
\eqref{eq:hyp} give $c|D\phi|^2\le V+C\sqrt V|D\phi|$.
This proves \eqref{eq:grad}. In a coordinate ball the oscillation
between two points is bounded by the segment length times the
supremum of $C\sqrt V$ on the segment, by mollification. Since
$\sqrt V(x)=O(\dist(x,z))$ near $z\in Z$, the differentiability
claim follows.
\end{proof}

We will use that $\sqrt V$ is Lipschitz. In coordinates on a
compact subchart Taylor's inequality for nonnegative $V$ gives
$|DV|^2\le C V$ near its zeros. To see the analogous estimate
with a small constant, let $G\ge0$ be $C^2$ near the origin,
with $G(0)=0$ and $D^2G(0)=0$. If $\|D^2G\|\le\eta^2$ in
a ball, then $|DG|\le\eta^2|x|$ in that ball. Taylor's inequality
applied at $x-DG(x)/\eta^2$ in the half-radius ball yields
$|DG(x)|^2\le2\eta^2G(x)$ there. It follows that
$\Lip(\sqrt G)$ can be made arbitrarily small. The bound extends
over the zeros by continuity and restriction to line segments.

\begin{proof}[Necessity in Theorem~\ref{thm:jets}]
At $z\in Z$ the momentum minimum is zero and unique, so $DW(z)=0$.
In coordinates centered there let $S=D^2W(z)$. Taylor expansion
gives
\[
  H(x,DW(x))=\tfrac12 x^t(S Q_z S+S B_z+B_z^t S-P_z)x
                         +o(|x|^2),
\]
proving \eqref{eq:ineq}. In addition,
\begin{equation}\label{eq:ker}
                    \ker P_z\subset\ker B_z\cap\ker S_z .
\end{equation}
Indeed, for $w\in\ker P_z$, \eqref{eq:hyp} along $tw$ gives
$B_z w=0$. Testing \eqref{eq:ineq} on $w$ then gives $S_z w=0$.
These inclusions hold for every field in the converse as well.
\end{proof}

\section{Two matrix facts}\label{sec:algebra}

Fix $z\in Z$ and temporarily suppress its subscript. A linear
change of coordinates makes $Q=I$. Split the space orthogonally
as $\ker P\oplus N$, with $N=(\ker P)^\perp$. By \eqref{eq:ker}
we can write
\begin{equation}\label{eq:block}
    P=\begin{pmatrix}0&0\\0&P_N\end{pmatrix},\qquad
    B=\begin{pmatrix}0&B_T\\0&B_N\end{pmatrix},\qquad
    S=\begin{pmatrix}0&0\\0&S_N\end{pmatrix},
\end{equation}
where $P_N>0$ on $N$. Either summand may be zero dimensional.

\begin{lem}[Largest Hessian]\label{lem:max}
There is a unique positive semidefinite solution $R$ of
$RQR+RB+B^t R=P$. It dominates every symmetric solution of
\eqref{eq:ineq}, is continuous as $z$ varies in $Z$, and
$F=QR+B$ satisfies $\sup_{t\ge0}\|\exp(-tF)\|<\infty$ at each
fixed $z$.
\end{lem}
\begin{proof}
Work first in the normalized coordinates. On $N$, solve the
matrix ordinary differential equation
\[
  \dot U=P_N-U^2-UB_N-B_N^t U,\qquad U(0)=0.
\]
On every interval of existence $\tfrac12 x^t U(T)x$ is the
minimum of
\[
           \tfrac12\int_0^T (X^t P_N X+|v|^2)\,dt,
               \qquad \dot X=-B_N X+v,\quad X(0)=x .
\]
Indeed the integrand plus the derivative of
$X^t U(T-t)X/2$ is $|v+U(T-t)X|^2/2$, and the feedback
realizing zero in this square exists. The value is nondecreasing
in the horizon and bounded by $C|x|^2$ by prescribing
$X(t)=e^{-t}x$. Thus the solution is global and converges
to a positive semidefinite equilibrium $R_N$. It is definite
because $P_N>0$.

For any positive semidefinite solution on $N$, the identity
\[
     (R_N+B_N)^t R_N+R_N(R_N+B_N)=P_N+R_N^2
\]
shows that $\exp(-t(R_N+B_N))$ decays exponentially. If $S_N$
satisfies the inequality and $E=S_N-R_N$, then
\[
  (R_N+B_N)^t E+E(R_N+B_N)\le -E^2 .
\]
Conjugating $E$ by the decaying semigroup gives a nondecreasing
family of symmetric forms tending to zero. Hence $E\le0$.
This proves maximality and uniqueness. Extension by zero on
$\ker P$ gives the full solution. In \eqref{eq:block} the
upper-right block of $\exp(-t(R+B))$ is an integral of a
decaying matrix and is bounded. Undoing the coordinate change
gives the assertion for $F$.

To check continuity there is no need to continue a splitting
through a rank change. The equality tested at a top unit
eigenvector bounds $\|R\|$ uniformly on compact coordinate sets,
using a lower bound for $Q$. Every subsequential limit solves
the limiting equality and is positive semidefinite. Uniqueness
proves continuity.
\end{proof}

\subsection{An affine choice of normal momentum}

In the splitting \eqref{eq:block} let $G\ge0$, let $b_0=(b_T^0,b_N^0)$
be a vector and define $B_*$ by $B_*v=(B_Tv,B_Nv)$. For tangential momentum $\sigma$, normal
position $v$ and normal momentum $p$, consider
\begin{equation}\label{eq:model}
 \mathcal H(v,\sigma,p)=-G-\tfrac12 v^tP_Nv+
       (b_0+B_* v)\cdot(\sigma,p)+\tfrac12(|\sigma|^2+|p|^2).
\end{equation}
Write $\widehat H(\sigma)=\max_v\min_p\mathcal H(v,\sigma,p)$.
There is a unique saddle pair $(v_*,p_*)$ for fixed $\sigma$.
Explicitly,
\begin{equation}\label{eq:saddle}
    (P_N+B_N^t B_N)v_*=B_T^t\sigma-B_N^t b_N^0,\qquad
    p_*=-b_N^0-B_N v_*.
\end{equation}
In particular it depends linearly on $\sigma,b_0$.

\begin{lem}\label{lem:affine}
For any $S$ satisfying \eqref{eq:ineq}, put $\rho=p_*-S_Nv_*$.
Then for every $v$,
\begin{equation}\label{eq:complete}
         \mathcal H(v,\sigma,\rho+S_Nv)\le\widehat H(\sigma).
\end{equation}
\end{lem}
\begin{proof}
At $(v_*,p_*)$ the two partial derivatives vanish. With
$w=v-v_*$ the difference between the two sides equals
\[
           \tfrac12 w^t
          (S_N^2+S_NB_N+B_N^t S_N-P_N)w\le0 .
\]
\end{proof}

The fact that the same $\rho$ works at all normal positions will
allow us to build a function on a neighborhood after estimating
only a tangential gradient. In particular no derivatives of
eigenvectors of $P_z$ with respect to $z$ enter the construction.

\section{Local construction near one equilibrium}\label{sec:local}

We now prove the converse in Theorem~\ref{thm:jets}. In this
section fix $z\in Z$, use the normalized linear coordinates of
Section~\ref{sec:algebra} centered there and write $q=(t,y)$,
where $t$ is tangential and $y\in N$. These names refer only
to the splitting at $z$. No manifold structure on $Z$ is assumed.

\begin{prop}[Local approximation]\label{prop:local}
Let $\phi$ be dominated and $S_z$ satisfy \eqref{eq:ineq}.
Given $\epsilon>0$ and a fixed $K\ge1$, there is a Lipschitz
function $g$ on a neighborhood of $z$ with
\begin{equation}\label{eq:local}
      |g-\phi|\le C_z V,\qquad
                  H(q,Dg)\le\epsilon V(q)\quad\text{a.e.}
\end{equation}
On a smaller neighborhood, for every $q$ with $V(q)>0$ there
is a covector $\ell_q$ such that
\begin{equation}\label{eq:affine}
  \mathop{\rm ess\,sup}_{|q'-q|\le K\sqrt{V(q)}}
  |Dg(q')-\ell_q-S_z(q'-q)|\le\epsilon\sqrt{V(q)} .
\end{equation}
The ball in \eqref{eq:affine} is contained in the original
neighborhood. Constants in the value bound can depend on the
chosen point and tolerance.
\end{prop}

\subsection{Coordinates and a trace}

The implicit function theorem applied to $D_y V=0$ gives a $C^1$
graph $y=m(t)$ with $m(0)=Dm(0)=0$. Write
\[
  v=y-m(t),\qquad G(t)=V(t,m(t)),\qquad b_0(t)=b(t,m(t)).
\]
If $N=\{0\}$, use $G=V$ and omit normal variables. We have
$G\in C^2$, since $DG(t)=D_t V(t,m(t))$, and $D^2G(0)=0$.
Moreover $Db_0(0)=0$ by \eqref{eq:ker}. Use $\mathcal H_t$
from \eqref{eq:model} with $G=G(t), b_0=b_0(t)$ and with
$P_N,B_*$ fixed at the center $z$.

In the estimates that follow a constant $C_z$ may change from
line to line and may depend on the fixed matrices at $z$, including
the inverse of $P_N$ when present. It can be taken independent
of a large parameter $M_1$ and a small parameter $\eta$ below,
unless dependence is indicated. First choose $M_1$ large, then
shrink the neighborhoods to make $\eta$ as small as needed.
We can arrange
\begin{equation}\label{eq:flat}
 \|Dm\|+\|Db_0\|+\Lip(\sqrt G)\le C\eta,\qquad
                      \|D^2 G\|\le\eta^2
\end{equation}
in supremum norms, by Section~\ref{sec:action}. Also, throughout
sufficiently small neighborhoods,
\begin{align}
  c_z(G+|v|^2)&\le V(t,y)\le C_z(G+|v|^2),\label{eq:compare}\\
  |H(t,y;\sigma,p)-\mathcal H_t(v,\sigma,p)|
       &\le C\eta(|v|^2+|\sigma|^2+|p|^2).
                                      \label{eq:taylor}
\end{align}
For the second bound restrict also to sufficiently small momenta.
Indeed the Taylor expansion of $V$ about $m(t)$ in the $y$
variables has quadratic part within $\eta$ of $P_N$, the expansion
of $b$ there differs from $b_0+B_* v$ by at most $\eta|v|$,
and $H_{pp}$ is close to the identity. The first bound follows
from positive definiteness on $N$.

Set $\psi_v(t)=\phi(t,m(t)+v)$ and $\psi=\psi_0$. The segment
bound following \eqref{eq:grad} implies
\begin{equation}\label{eq:tracebounds}
  |D\psi|\le C_z\sqrt G\quad\text{a.e.},\qquad
  |\psi_v-\psi|\le C_z |v|(\sqrt G+|v|).
\end{equation}
For the first inequality, integrate the gradient estimate along
the graph using mollification of $\phi$ in the full coordinate
space, or divide the segment bound by the difference in $t$
and take limits. For the second, use the normal segment.

\subsection{Smoothing only in soft directions}

Choose a nonnegative smooth even probability kernel $\zeta$ in the
tangential unit ball. At points with $G(t)>0$ put
\[
  r(t)=M_1\sqrt{G(t)},\qquad
  \Psi(t)=\int\psi(t+r(t)\xi)\zeta(\xi)\,d\xi,\qquad
  \sigma(t)=D\Psi(t).
\]
On $\{G=0\}$ set $\Psi=\psi$. Take $M_1\eta$ small so that
$\sqrt G$ is comparable with $\sqrt{G(t)}$ on the averaging ball.
Work on a smaller patch so all balls are in the larger coordinate
domain. In the case of no tangential variables, $\Psi$ is simply
the value at the center, $G=0$, and $\sigma$ is absent.

\begin{lem}\label{lem:smoothtrace}
On a sufficiently small convex patch $\Psi$ is $\Cone$ and
\begin{align}
  |\Psi-\psi|&\le C_z M_1 G,\qquad
        |\sigma|\le C_z\sqrt G,\label{eq:sigmasize}\\
  \Lip(\sigma)&\le C_z(M_1^{-1}+M_1\eta^2).
                                                 \label{eq:sigmalip}
\end{align}
\end{lem}
\begin{proof}
The first estimate follows from \eqref{eq:tracebounds}. Write
$J(t,r)=\int\psi(t+r\xi)\zeta(\xi)d\xi$ with radius independent
of the center for the moment. At $r=r(t)>0$ its first partial
derivatives in $t,r$ are $O_z(\sqrt{G(t)})$. Second partial
derivatives are $O_z(\sqrt{G(t)}/r)$, by differentiating the
rescaled kernels once against the first weak derivatives of
$\psi$. The radius has $|Dr|\le C M_1\eta$ and
$|D^2r|\le C M_1\eta^2/\sqrt{G(t)}$ by \eqref{eq:flat} and
$|DG|\le C\eta\sqrt G$. Thus the chain rule gives the asserted
bounds off the zero set. At a zero the first inequality of
\eqref{eq:sigmasize} and \eqref{eq:tracebounds} give derivative
zero, with continuity of the gradient by its size bound. The
Hessian bound off the zero set now gives \eqref{eq:sigmalip}
along any segment, using that the gradient vanishes on the
closed zero set.
\end{proof}

\subsection{The tangential inequality}

The correction in Lemma~\ref{lem:affine} requires information at
all nearby normal positions. The next estimate supplies it even
though the averaged trace was taken on one graph.
\begin{lem}\label{lem:reduced}
With the preceding choices,
\begin{equation}\label{eq:reduced}
  \max_v\min_p\mathcal H_t(v,\sigma(t),p)
                 \le C_z(M_1^{-1}+M_1\eta)\,G(t).
\end{equation}
\end{lem}
\begin{proof}
When $G(t)=0$, one has $b_0=\sigma=0$, so the assertion follows
from \eqref{eq:saddle}. Otherwise put $a=\sqrt{G(t)}$ and
$r=M_1a$. The maximizer in \eqref{eq:reduced} has norm at most
$C_z a$ by \eqref{eq:saddle}, \eqref{eq:sigmasize} and
\eqref{eq:hyp}. Fix $D$ larger than this constant, depending
only on the central data and the uniform bounds above.

Use positions $(t',m(t')+v)$ with $|t'-t|\le r$ and $|v|\le Da$.
Here $V\le C_z a^2$, so both components of the gradient of
$\phi$ are $O_z(a)$ almost everywhere. Write $p$ for its normal
component. Its tangential component is
$D\psi_v(t')-Dm(t')^t p$ almost everywhere in $(t',v)$ by the
change of coordinates. In the inequality $H\le0$, replace the
tangential component by $D\psi_v(t')$, and apply \eqref{eq:taylor}
at $t'$. In $\mathcal H_{t'}$ replace $b_0(t'),G(t')$ by
$b_0(t),G(t)$. The changes in these coefficients are bounded
respectively by $C\eta M_1 a$ and $C\eta M_1 a^2$ by
\eqref{eq:flat}. Thus
\[
  \mathcal H_t(v,D\psi_v(t'),p)\le C_z M_1\eta\, a^2
                                    \quad\text{a.e. in }(t',v).
\]
Average with the kernel of fixed radius $r$ in $t'$. By Fubini
and convexity in both momenta,
\[
    \min_p\mathcal H_t(v,\bar\sigma_v,p)\le C_z M_1\eta\,a^2,\qquad
    \bar\sigma_v=\int D\psi_v(t+r\xi)\zeta(\xi)d\xi .
\]
This holds for almost every $v$ in the ball, hence for every $v$
there since the averaged derivative is continuous in $v$ by
integration by parts against the smooth kernel.

By \eqref{eq:tracebounds}, $|\psi_v-\psi|\le C_z a^2$ on the
averaging ball. Integration by parts with $r$ fixed yields
$|\bar\sigma_v-\bar\sigma_0|\le C_z a^2/r$. The radius derivative
in $\sigma(t)=D\Psi(t)$ contributes at most $C_z M_1\eta a$,
so
\[
              |\bar\sigma_v-\sigma(t)|
                       \le C_z(M_1^{-1}+M_1\eta)a .
\]
The minimizing $p$ for fixed $v$ is $-b_N^0(t)-B_Nv$, independent
of the tangential momentum. Changing the latter from
$\bar\sigma_v$ to $\sigma(t)$ thus costs at most
$C_z(M_1^{-1}+M_1\eta)a^2$. The chosen ball contains the
maximizer, proving \eqref{eq:reduced}.
\end{proof}

\subsection{Insertion of the given normal Hessian}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Use \eqref{eq:saddle} with the functions $\sigma(t)$ and $b_0(t)$,
and put
\[
   \rho(t)=p_*(t)-S_N v_*(t),\qquad
   g(t,y)=\Psi(t)+\rho(t)\cdot v+\tfrac12 v^t S_N v,\quad v=y-m(t).
\]
Write $\omega=M_1^{-1}+M_1\eta$. The estimates give
\[
       |\rho(t)|\le C_z\sqrt{G(t)},\qquad
       \Lip(\rho)+\Lip(\sigma)\le C_z\omega .
\]
By \eqref{eq:tracebounds} and \eqref{eq:sigmasize} the value error
is bounded by $C_z(1+M_1)V$. Almost everywhere the gradient is
\begin{equation}\label{eq:localgrad}
  Dg=\left(\sigma+D\rho^t v-Dm^t(\rho+S_Nv),\ \rho+S_Nv\right).
\end{equation}
The two extra terms in the first component have size at most
$C_z\omega\sqrt V$. All components are bounded by $C_z\sqrt V$.
Thus \eqref{eq:complete}, \eqref{eq:reduced} and \eqref{eq:taylor}
give $H(q,Dg)\le C_z\omega V(q)$.

For $q=(t,y)$ take $\ell_q=(\sigma(t),\rho(t)+S_N(y-m(t)))$.
On the ball in \eqref{eq:affine}, $\sqrt{V(q')}\le C_K\sqrt{V(q)}$
by Lipschitz continuity. In \eqref{eq:localgrad} the changes of
$\sigma,\rho,m$ are at most $C_z K\omega\sqrt{V(q)}$. The linear
change $S_N(y'-y)$ is exactly the normal component of
$S_z(q'-q)$. This proves \eqref{eq:affine} with error constant
$C_{z,K}\omega$. Choosing $M_1$ sufficiently large and then $\eta$
sufficiently small gives the stated tolerances. The final shrinking
of the patch ensures that all required balls lie inside the
construction.
\end{proof}

\section{An approximation with uniform Hessian control}\label{sec:smoothing}

We next smooth off $Z$ without losing the relative error in
\eqref{eq:local}. The approximation below need not be twice
differentiable on $Z$. We will remedy this in the next section.

\begin{prop}\label{prop:approx}
For a continuous field $S$ satisfying \eqref{eq:ineq}, a dominated
$\phi$ and every $0<\epsilon<1$, there is $u\in C^1(M)\cap C^2(M\setminus Z)$
such that for some finite $C_\epsilon$,
\begin{align}
  |u-\phi|&\le C_\epsilon V,\qquad
       \|u-\phi\|_\infty<\epsilon,\qquad H(x,Du)\le\epsilon V,
                                                    \label{eq:approx}\\
  |\nabla^2 u(x)-S_{z(x)}|&\le\epsilon
                            \quad(0<V(x)<v_\epsilon) .\label{eq:nearb}
\end{align}
Here $v_\epsilon>0$, $z(x)$ is any nearest point of $Z$, and tensors
are compared by short parallel transport for the auxiliary metric.
One has $|Du|\le C\sqrt V$ with a constant independent of
$\epsilon,\phi$.
\end{prop}

We use a fixed finite smooth atlas with relatively compact subcharts
and a smooth partition of unity subordinate to them. All radii
below are within the larger coordinate domains. Constants without
a subscript in the following proof may depend on this atlas and
the Hamiltonian and field $S$, but are independent of the smaller
local patches to be chosen. For $0<\theta\le1$ the estimate
\begin{equation}\label{eq:generic}
         H(x,p)\le\theta V(x)\quad\Longrightarrow\quad
                                |p|\le C\sqrt{V(x)}
\end{equation}
follows as in Lemma~\ref{lem:action}.

\subsection{Patching before smoothing}

We first construct a Lipschitz function $g$ with the following
properties for an arbitrarily small number $\eta>0$:
\begin{align}
 H(x,Dg)&\le\eta V(x)\quad\text{a.e.},\qquad
               |g-\phi|\le C_\eta V .\label{eq:raw}\\
 \mathop{\rm ess\,sup}_{|x'-x|\le c_0\sqrt{V(x)}}
 |Dg(x')-\ell_x-S_{z(x)}(x'-x)|&\le \eta\sqrt{V(x)}
                           \quad(0<V(x)<v_0).\label{eq:rawaff}
\end{align}
Here \eqref{eq:rawaff} is required in each fixed subchart, with an
appropriate covector $\ell_x$, using components of $S_{z(x)}$
in that chart. The constant $c_0>0$ is fixed, small enough that
$\sqrt{V(x')}$ and $\sqrt{V(x)}$ are comparable on the ball,
and $v_0$ may shrink. We can make $\|g-\phi\|_\infty$ arbitrarily
small.

For each point of $Z$ take a patch from Proposition~\ref{prop:local}
with tolerance smaller than a fixed small multiple of $\eta$,
and use a finite subcover. We spell out the change of coordinates
in this step. The initial normalization of $Q$ uses uniformly
bounded linear maps and inverses, by compactness. The transitions
between the fixed charts on compact subcharts have bounded first
and second derivatives. Choose $K$ in Proposition~\ref{prop:local}
large enough for the images of the balls in \eqref{eq:rawaff}.
Under the change of chart the constant covector term is multiplied
by the transpose Jacobian at the center of the ball. Its size is
$O(\sqrt{V(x)})$ by \eqref{eq:generic} and \eqref{eq:affine}.
Variation of this Jacobian over the ball thus gives error $O(V(x))$.
The matrix of the affine part transforms by congruence up to the
same order by Taylor expansion of the coordinate map. Shrink the
patches so that the transformed central matrix is as close as
needed to $S_{z(x)}$, by continuity of $S$ on $Z$ and of the
Jacobians. This is possible in the finitely many fixed charts
meeting any given central point, using compact subcharts. Thus
each local function $g_i$ satisfies \eqref{eq:rawaff} on its
smaller patch with tolerance $\eta/3$ after shrinking $v_0$.
This procedure only compares the full matrices at nearby points.

Use a smooth partition $\chi_i$ near $Z$ with supports compactly
inside these smaller patches. The function $g_0=\sum_i\chi_i g_i$
satisfies $|g_0-\phi|\le C_\eta V$. Its derivative is
\[
             Dg_0=\sum_i\chi_i Dg_i+
                               \sum_i(g_i-\phi)D\chi_i .
\]
The second sum is $O_\eta(V)$. On a ball of radius
$c_0\sqrt{V(x)}$, replacing the first weights by their values
at $x$ costs $O_\eta(V(x))$ by \eqref{eq:generic}. For small
$v_0$ the ball is in every smaller patch whose weight is active
somewhere on the ball, by the support margins and finiteness.
This proves \eqref{eq:rawaff} near $Z$ with the weighted covector.
By convexity and $|H_p(x,p)|\le C\sqrt V$ for $|p|\le C'\sqrt V$,
we obtain $H(x,Dg_0)\le(\eta/2)V$ there.

To return to $\phi$ outside a small neighborhood, use
$g=\phi+\chi(V)(g_0-\phi)$ where $\chi=1$ below some positive
level and $\chi=0$ above a larger small level. The transition
can be taken with $|v\chi'(v)|$ as small as desired by using a
long interval in $\log v$. Since $|DV|\le C\sqrt V$, the derivative
error is at most $C_\eta\sup |v\chi'(v)|\sqrt V$. Convexity
and the preceding momentum derivative bound give
\eqref{eq:raw}. Choose the upper transition level small enough
for the prescribed uniform value error and then the lower level
to ensure the derivative bound. This proves both properties of $g$.

\subsection{Smoothing with a variable radius}

\begin{proof}[Proof of Proposition~\ref{prop:approx}]
For $x\notin Z$ put $r(x)=\delta\sqrt{V(x)}$, with $\delta<c_0$
small and fixed. In each fixed chart average
\[
             g^\delta(x)=\int g(x+r(x)\xi)\zeta(\xi)\,d\xi
\]
using a smooth even probability kernel supported in the unit ball
of the full dimension. We have
\begin{equation}\label{eq:rad}
             |Dr|\le C\delta,\qquad
             |D^2r|\le C\delta/\sqrt{V(x)} .
\end{equation}
The value error from $g$ is $O(\delta V)$ by \eqref{eq:generic}.
The gradient differs from the direct average of $Dg$ by at
most $C\delta\sqrt V$ because of $Dr$. At all momenta being
averaged $|D_xH|+|H_p|\le C\sqrt{V(x)}$ on the averaging ball.
Here $D_x H(x,0)=-DV(x)$ and the momentum derivatives are
controlled by \eqref{eq:hyp}. Jensen's inequality, with
$V(x')=V(x)+O(\delta V(x))$ on the ball, gives
\begin{equation}\label{eq:regbound}
           H(x,Dg^\delta)\le C(\eta+\delta)V(x).
\end{equation}

We claim that near $Z$ the ordinary coordinate Hessian satisfies
\begin{equation}\label{eq:regH}
       |D^2 g^\delta(x)-S_{z(x)}|
                             \le C(\eta/\delta+\delta^2).
\end{equation}
At this fixed center subtract a quadratic polynomial with
gradient $\ell_x+S_{z(x)}(x'-x)$ from $g$. By \eqref{eq:rawaff}
the remaining gradient is bounded on the averaging ball by
$\eta\sqrt{V(x)}$. For the convolution of the remainder as a
function of center and independent radius, first partial derivatives
are bounded by $C\eta\sqrt{V(x)}$, and second ones by
$C\eta\sqrt{V(x)}/r$. Indeed the first derivatives integrate
the weak gradient against fixed kernels in $\xi$, and one more
differentiation of the scaled kernels gives the factor $1/r$.
Using \eqref{eq:rad} yields the term $C\eta/\delta$. For the
polynomial, averaging adds a constant multiple of $r(\cdot)^2$
because the first kernel moment is zero. Its second derivatives
are bounded by $C\delta^2$ since $r^2=\delta^2 V$. This proves
\eqref{eq:regH} without differentiating $\ell_x$ or $z(x)$.

Combine the averages with the fixed smooth partition of unity.
The derivatives of the partition add $O(\delta V)$ to the weighted
gradient, using the value errors from the same $g$. Thus
\eqref{eq:regbound} persists with a fixed factor. In the Hessian
they add $O(\sqrt V)$, by the gradient bounds and subtraction of
the common value $g(x)$ in the second derivative of the weights.
Christoffel symbol corrections are $O(\sqrt V)$ as well. The
difference between coordinate comparison and short parallel
transport tends uniformly to zero as $V\to0$, since
$\dist(x,Z)\to0$ and $S$ is bounded. Choose $\delta$ sufficiently
small and then $\eta$ sufficiently small compared to $\delta$.
Construction of $g$ with this $\eta$ followed by shrinking the
final level $v_\epsilon$ gives all required estimates on $M\setminus Z$.

Extend the resulting $u$ by $\phi$ on $Z$. Since $u-\phi=O_\epsilon(V)$,
Lemma~\ref{lem:action} gives differentiability with derivative
zero there. The estimate \eqref{eq:generic} gives continuity of
the derivative. This completes the proof.
\end{proof}

\section{Exact interpolation on the zero set}\label{sec:jets}

\begin{proof}[Sufficiency in Theorem~\ref{thm:jets}]
If $Z=M$ then $\phi$ is constant by \eqref{eq:grad} and $S=0$
by \eqref{eq:ker}. Otherwise choose a decreasing sequence
$\theta_j\downarrow0$ with $0<\theta_j<1-\alpha$. Apply
Proposition~\ref{prop:approx} with field $S$ to the dominated
function
\[
                        \phi_j=\frac{\alpha}{1-\theta_j}\phi .
\]
Domination follows since $d\ge0$. Use tolerances less than
$\min(\theta_j/4,\epsilon/2,1/j)$ and multiply the resulting
functions by $1-\theta_j$, calling them $W_j$. We have
\begin{align}
  |W_j-\alpha\phi|&\le C_j V,\qquad
                  \|W_j-\alpha\phi\|_\infty<\epsilon/2,\\
  |DW_j|&\le C\sqrt V,\qquad
               H(x,DW_j)\le -\theta_j V/2 .\label{eq:strict}
\end{align}
The last estimate follows from convexity and $H(x,0)=-V$.
For some $b_j>0$ the Hessian differs from $S_{z(x)}$ by at
most $\omega_j\to0$ when $0<V(x)<b_j$. This uses boundedness
of $S$ and $\theta_j\to0$.

We interpolate from $W_j$ to $W_{j+1}$ in a strip
$l_j\le V\le u_j$, with $u_j<\min(b_j,b_{j+1},1/j)$ and
$u_{j+1}<l_j/2$. Choose $u_j$ small enough also that
$(C_j+C_{j+1})\sqrt{u_j}\le 1/j$. Use
\[
       W=(1-\chi_j(V))W_j+\chi_j(V)W_{j+1},
\]
where the cutoff is zero above $u_j$ and one below $l_j$,
and is constant near both ends. As before use a long logarithmic
interval, now requiring
\[
       \sup_{v>0}\big(v|\chi_j'(v)|+v^2|\chi_j''(v)|\big)\le\delta_j .
\]
The numbers $\delta_j$ can be arbitrarily small. Select $u_j$,
then $l_j$ and the cutoff, then the next upper level. Use $W_1$
above the first strip and $W_{j+1}$ between consecutive strips.

In the strip the gradient error beyond the convex combination
is bounded by $C(C_j+C_{j+1})\delta_j\sqrt V$, since
$|DV|\le C\sqrt V$. As $|H_p(x,p)|\le C\sqrt V$ on the resulting
range when this coefficient is small, \eqref{eq:strict} implies
$H(x,DW)<0$ there by choosing $\delta_j$ sufficiently small
relative to $\theta_{j+1}/(1+C_j+C_{j+1})$. The corresponding
Hessian error is bounded by
\[
    2|D(\chi_j(V))|\,|D(W_j-W_{j+1})|
             +|\nabla^2(\chi_j(V))|\,|W_j-W_{j+1}|
          \le C(1+C_j+C_{j+1})\delta_j .
\]
Make this at most $1/j$ as well. We obtain a $C^2$ function
off $Z$ with
\begin{equation}\label{eq:off}
 \begin{split}
   |DW|\le C\sqrt V,\qquad W-\alpha\phi=o(\sqrt V),\\
   |\nabla^2 W(x)-S_{z(x)}|\to0\qquad (V(x)\downarrow0).
 \end{split}
\end{equation}
The value estimate on gaps between strips follows from the
choice of $u_j$. The uniform approximation in
\eqref{eq:interpolate} holds everywhere.

Put $W=\alpha\phi$ on $Z$. Since $\sqrt V(x)=O(|x-z|)$ near
$z\in Z$, \eqref{eq:off} and Lemma~\ref{lem:action} give a $C^1$
extension with $DW=0$ on $Z$. We verify its second derivative.
For $z'\to z$ through $Z$, Taylor's formula for $V$ gives
\[
     (z'-z)^tP_z(z'-z)=o(|z'-z|^2),\qquad
                S_z(z'-z)=o(|z'-z|).
\]
The second statement follows since every limiting unit secant
is in $\ker P_z\subset\ker S_z$. For any $x\notin Z$ sufficiently
close to $z$, let $z'$ be the last point of $Z$ on the straight
coordinate segment from $z$ to $x$. Integrate the derivative of
$DW$ from $z'$ to $x$, using continuity at $z'$ and the uniform
Hessian limit in \eqref{eq:off}. In coordinates the connection
correction tends to zero by the first derivative estimate.
Consequently
\[
          DW(x)=S_z(x-z')+o(|x-z|)
                       =S_z(x-z)+o(|x-z|).
\]
The same conclusion holds when $x\in Z$ by the secant estimate.
This proves twice differentiability at $z$ and continuity of the
Hessian everywhere. The proof is complete.
\end{proof}

\begin{remark}[Why allow a contraction of the trace?]
Suppose $z_1,z_2\in Z$ are joined by a minimizing action path
along which a dominated function saturates the cost difference.
A strictly negative Hamiltonian on a compact interior subarc
outside $Z$ forces a strict inequality there by integration of
the Legendre inequality. For an explicit example take the
one-dimensional mechanical cost with two isolated zeros and use
the distance to one of them. Equality along a minimizing arc in
the length metric $\sqrt V\,|dx|$ forces $|DW|=\sqrt V$ almost
everywhere on the arc. A general theorem requiring strictness
cannot retain every uncontracted trace.
\end{remark}

\section{Elliptic bounds and the balance equation}\label{sec:elliptic}

We give details for \eqref{eq:main}, including the possibility of
an unbounded additive part of $u_h$ as $\lambda/h\to0$.
Constants can depend on fixed $f$. It suffices to take $h>0$
small and $0\le\lambda\le1$.

\begin{lem}\label{lem:elliptic}
For small $h$ there is a classical solution of \eqref{eq:main}.
It is unique for $\lambda>0$. For $\lambda=0$ the constant is
unique and solutions differ by an additive constant. Uniformly
as the two parameters tend to zero,
\[
                 \|Du_h\|_\infty+\|e_h\|_\infty\le C .
\]
If $e_h\to0$ uniformly, every uniform limit after subtraction
of constants is dominated.
\end{lem}
\begin{proof}
For positive discount use a truncation in momentum. Choose a large
constant $C_0$ greater than $\max V+2\|f\|_\infty+1$. Choose $R_0$
so large that $H$ and $|p|^2$ exceed $2C_0$ for $|p|\ge R_0$.
Use a smooth cutoff to interpolate between $H$ on $|p|\le R_0$
and $|p|^2$ on $|p|\ge R_0+1$, calling the result $\widetilde H$.
Use continuation with
$H_t=(1-t)|p|^2+t\widetilde H$ and right-hand side $t s_h f$ for
$0\le t\le1$. Comparison at extrema gives $|\lambda u|\le
\max V+s_h\|f\|_\infty$. More precisely
$\lambda u\ge -s_h\|f\|_\infty$ at every point.

At a maximum of $|Du|^2/2$, let $p=Du$, $S=\nabla^2 u$ with
respect to the auxiliary metric. Then $Sp^\sharp=0$.
Differentiating the equation, contracting with the gradient
and using the second derivative test gives
\[
  c h|S|^2\le C(1+|p|^3)+C h |S||p|.
\]
To see the terms, use covariant derivatives in normal coordinates
at the maximum. The differentiated momentum term times the
gradient vanishes by $Sp^\sharp=0$. The horizontal derivatives
of $H_t$ are bounded by $C(1+|p|^2)$ for the fixed truncation.
The derivatives of $A$ give $C h|S||p|$ and the commutator of
third derivatives and lower-order terms cost at most
$C h(|p|^2+|p||S|)$. The positive discount term can be dropped.

After absorption this bounds $|p|$ uniformly, since for large $|p|$
the equation forces $h|S|\ge c'|p|^2$ by the quadratic tail.
At the maximum we now have $h|S|\le C\sqrt h$. Therefore
\[
              H_t(x,p)\le 2 s_h\|f\|_\infty+O(\sqrt h).
\]
For $h$ small this is less than $2C_0$ uniformly in
$0<\lambda\le1$. Thus $|Du|<R_0$ throughout. All constants
in this last step are taken after fixing the truncation.

For fixed $h,\lambda>0$ these estimates give the usual continuity
argument. The solution at $t=0$ is zero, the elliptic
linearization is invertible by the positive zeroth-order term,
and the fixed-parameter value and gradient bounds give
$W^{2,p}$ bounds for finite $p>1$, followed by Schauder estimates.
Bootstrapping gives the differentiability used in the estimate.
This proves existence with the original Hamiltonian. For $\lambda=0$
take the limit at fixed $h$ after subtraction of a value at one
point. The oscillation and $\lambda u$ bounds give the same
compactness for these normalized functions. Comparison at
extrema of differences gives uniqueness of the constant, and
the strong maximum principle applied to the difference gives
uniqueness modulo constants.

Finally, if $e_h\to0$, a smooth test touching a limit from above
at $x$ gives $H(x,D\phi(x))\le0$ by the maximum principle at
nearby contacts, making the contact strict first. At a point
of differentiability of the limit $u$, in coordinates centered
there, maximize $u(y)-Du(0)y-n|y|^2$ on a small ball. The maximizers
$y_n$ tend to zero with $n|y_n|\to0$ by differentiability.
The test inequalities yield $H(x,Du(x))\le0$ there. Apply
Lemma~\ref{lem:action}.
\end{proof}

\begin{lem}[Tilted minimum]\label{lem:min}
For any initial probability $\mu_h$,
\begin{equation}\label{eq:dual}
   \min_{\nu\in\cP(M)}\left\{\cF_h(\nu)+\int f\,d\nu\right\}
                         =\frac{1}{s_h}\int e_h\,d\mu_h .
\end{equation}
In particular any probability $\nu$ stationary for
$h\cD+v\cdot D$ satisfies
\begin{equation}\label{eq:uppertest}
         \int e_h\,d\nu\le \int(L(x,-v(x))+s_h f(x))\,d\nu .
\end{equation}
\end{lem}
\begin{proof}
The equation and the Legendre inequality give
\[
           L(x,-v)+s_h f(x)
              \ge e_h(x)-h\cD u_h(x)-Du_h(x)v
\]
with equality at $v_*(x)=-H_p(x,Du_h(x))$. Integrate against a
feasible $\pi$ and use \eqref{eq:constraint}. The integral of
the right side equals $\int e_h\,d\mu_h$ for both conventions
in \eqref{eq:main}. Stationary probabilities give
\eqref{eq:uppertest} directly.

For equality take the diffusion generated by $h\cD+v_*\cdot D$
started from $\mu_h$. For positive discount use
$\nu=\int_0^\infty \lambda e^{-\lambda t}\Law(X_t)\,dt$.
Integration by parts in time gives \eqref{eq:constraint} for
$\pi=(\id,v_*)_\#\nu$. At zero discount use an invariant
probability of this diffusion, available by time averaging
on the compact state space. In either case equality holds.
\end{proof}

\section{Stationary tests at one equilibrium}\label{sec:upper}

The following construction uses the same $R_z$ as the interpolation
theorem. The antisymmetric part of the linear drift matters when
$Q_z$, $A_z$ and $B_z$ do not share eigenspaces.

\begin{prop}\label{prop:test}
For each $z\in Z$ there are smooth vector fields $v_h$ and
probabilities $\nu_h$ stationary for $h\cD+v_h\cdot D$ such that
\begin{equation}\label{eq:station}
            \nu_h\rightharpoonup\delta_z,\qquad
             \limsup_{h\downarrow0}\frac1h
                 \int L(x,-v_h(x))\,d\nu_h\le a(z).
\end{equation}
\end{prop}
\begin{proof}
Work in a fixed chart centered at $z$ and suppress the subscript
$z$ on the matrices there. Put $F=QR+B$ as before. For
$\eta>0$ the matrix $F_\eta=F+\eta I$ has a decaying negative
semigroup. Let
\begin{equation}\label{eq:lyap}
 \Sigma=2\int_0^\infty e^{-tF_\eta} A e^{-tF_\eta^t}\,dt,\qquad
                  F_\eta\Sigma+\Sigma F_\eta^t=2A .
\end{equation}
This matrix is positive definite with norm $O_z(1/\eta)$ by
Lemma~\ref{lem:max}. The matrix $K=F_\eta\Sigma-A$ is skew-symmetric.

Choose a smooth positive density $dm$ equal to coordinate Lebesgue
measure near $z$. Take a smooth $J$ with unique minimum zero at
$z$ and $J(x)=x^t\Sigma^{-1}x/2$ nearby. Define
$d\nu_{h,\eta}=C_{h,\eta}e^{-J/h}dm$. Extend the constant
skew-symmetric contravariant tensor $K$ from this neighborhood
to a smooth skew tensor by a cutoff. To specify a global drift
$v_{h,\eta}$, define the generator on smooth functions by
\begin{equation}\label{eq:statgen}
   (h\cD+v_{h,\eta}\cdot D)\psi
       =h e^{J/h}\divv_m\!\left(
                   e^{-J/h}(A-K)D\psi\right).
\end{equation}
Here $A$ in the generator is the full principal tensor $A(x)$.
The principal parts agree because $K$ is skew. The right side
has integral zero against $\nu_{h,\eta}$, proving stationarity.
In the local chart the drift satisfies
\[
         v_{h,\eta}(x)=-(A+K)\Sigma^{-1}x+O_\eta(|x|^2+h)
                  =-F_\eta x+O_\eta(|x|^2+h).
\]
The sign of $K$ changes when the derivative of the density is
contracted against the first index. For fixed $\eta$ the fields
are uniformly bounded on the entire manifold.

The dual at the equilibrium has the expansion
\begin{equation}\label{eq:Lexp}
     L(x,w)=\tfrac12 x^t P x+
               \tfrac12(w-Bx)^t Q^{-1}(w-Bx)+o(|x|^2+|w|^2).
\end{equation}
Indeed expand in $w$ about $b(x)=H_p(x,0)$, where the value
is $V(x)$, the first derivative is zero and the second derivative
is $H_{pp}(x,0)^{-1}$. With fixed $\eta$ the Gaussian covariance
is $h\Sigma$ up to exponentially small tails. Rescaling in
\eqref{eq:Lexp} gives
\[
 \lim_{h\to0}\frac1h\int L(x,-v_{h,\eta})\,d\nu_{h,\eta}
       =\tfrac12\tr\!\left(
       [P+(QR+\eta I)^t Q^{-1}(QR+\eta I)]\Sigma\right).
\]
By the Riccati equality the bracket is
$R F_\eta+F_\eta^t R+\eta^2 Q^{-1}$. Equation \eqref{eq:lyap}
reduces the result to
\[
          \tr(A R)+\tfrac{\eta^2}{2}\tr(Q^{-1}\Sigma)
                          =a(z)+O_z(\eta).
\]
First taking $h\to0$ for fixed $\eta$ and then $\eta\to0$ gives
\eqref{eq:station} by a diagonal choice of the fields and laws.
\end{proof}

\section{Proof of the selection formula}\label{sec:selection}

By Lemma~\ref{lem:elliptic}, the oscillation of $u_h$ is uniformly
bounded. The lower bound $e_h\ge s_h\min f$ follows at a minimum
of $u_h$ for both conventions in \eqref{eq:main}. Applying
\eqref{eq:uppertest} with Proposition~\ref{prop:test} at any
one equilibrium gives an upper bound $C s_h$ for the mean of
$e_h$. Since its oscillation is at most $C\lambda$ we obtain
\begin{equation}\label{eq:costbound}
          \|e_h\|_\infty\le C s_h,\qquad
          \osc(e_h/s_h)\le C\tau_h .
\end{equation}
For every uniform limit $E$ of $e_h/s_h$ we also have
\begin{equation}\label{eq:atZ}
                E(z)\le (1-\tau)a(z)+f(z)
                                      \qquad(z\in Z),
\end{equation}
by the same test at $z$. The family $e_h/s_h$ is precompact
by the gradient bound.

\begin{lem}[Contact at an equilibrium]\label{lem:contact}
Let $W\in C^2(M)$ be a critical subsolution strict off $Z$ with
$D^2W|_Z=R$. Suppose along a sequence
$u_h-u_h(x_0)\to u$ and $e_h/s_h\to E$ uniformly. Then there is a
point $z\in Z$ maximizing $W-u$ on $M$ with
\[
                        E(z)\ge(1-\tau)a(z)+f(z).
\]
\end{lem}
\begin{proof}
At a maximum $x_h$ of $W-u_h$ the gradients agree and
$\cD u_h\ge\cD W$. Consequently
\begin{equation}\label{eq:contact}
 \frac{e_h(x_h)}{s_h}\ge f(x_h)+(1-\tau_h)\cD W(x_h)
                        -\frac{H(x_h,DW(x_h))}{s_h}.
\end{equation}
The last term is nonnegative. By strictness and
\eqref{eq:costbound} every limiting contact lies in $Z$.
At such a point $\cD W=\tr(A R)$ since $DW=0$ there. Take a
subsequence and pass to the limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pde}]
Suppose $\tau>0$. Then $u_h$ is bounded by \eqref{eq:costbound}.
For any subsequential limit $u$, one has $E=\tau u$, and $u$
is dominated by Lemma~\ref{lem:elliptic}. Therefore
\eqref{eq:atZ} gives $u\le U_f$ with $U_f$ as in
\eqref{eq:selected}. The triangle inequality implies $U_f$ is
itself dominated.

By Theorem~\ref{thm:jets}, choose $W_j$ strict off $Z$ with
$D^2W_j|_Z=R$ and $W_j\to U_f$ uniformly, using contractions
tending to one. For each fixed $j$, Lemma~\ref{lem:contact}
gives a maximizer $z_j$ of $W_j-u$ with
\[
         u(z_j)\ge\frac{(1-\tau)a(z_j)+f(z_j)}{\tau}
                          \ge U_f(z_j).
\]
Hence $\max(W_j-u)\le\|W_j-U_f\|_\infty$. Letting $j\to\infty$
proves $u=U_f$ and gives convergence of the full family.

Suppose $\tau=0$. Every limit $E$ is constant by
\eqref{eq:costbound}, with $E\le m_f$ by \eqref{eq:atZ}.
Use Theorem~\ref{thm:jets} with zero trace and field $R$ in
Lemma~\ref{lem:contact}. This gives $E\ge m_f$, hence
$e_h/s_h\to m_f$. Every contact obtained from that lemma for
any of the allowed $W$ must now belong to $Z_f$.

For a normalized limit $u$ set
$U(x)=\min_{z\in Z_f}\{d(x,z)+u(z)\}$. Domination gives
$u\le U$ with equality on $Z_f$, and $U$ is dominated.
Approximate $U$ by strict subsolutions with Hessian $R$ exactly
as above. The contact points belong to $Z_f$, proving $u=U$.
If all points of $Z_f$ have zero mutual cost then $u$ is constant
on $Z_f$ and the functions $d(\cdot,z)$ for $z\in Z_f$ agree.
Normalization now gives the claimed unique limit.
\end{proof}

\section{The limit of the occupation costs}\label{sec:transport}

The passage to costs uses the full family of right-hand sides in
\eqref{eq:main}. We give the compactness argument explicitly since
it avoids a long-time approximation of the individual controlled
paths in constructing recovery sequences.

\begin{lem}[Determination by linear perturbations]\label{lem:tilts}
Let $X=\cP(M)$ with its weak topology. Let $F_n:X\to[0,\infty]$
be convex and suppose for every smooth $f$ that
\begin{equation}\label{eq:tilt}
    \inf_X\left(F_n+\int f\,d\nu\right)
                    \ \longrightarrow\
    \inf_X\left(F+\int f\,d\nu\right)
\end{equation}
for a proper nonnegative lower semicontinuous convex function $F$.
Then $F_n$ $\Gamma$-converges to $F$.
\end{lem}
\begin{proof}
From any subsequence extract a further subsequence on which the
infima of $F_n$ over every member $O$ of a countable open base
converge in $[0,\infty]$. This is possible since $X$ is compact
metrizable. Define
\[
           G(\nu)=\sup_{O\ni\nu}\lim_n\inf_O F_n .
\]
This is lower semicontinuous and the subsequence $\Gamma$-converges
to $G$. Indeed the lower bound follows by eventual membership
in every $O\ni\nu$. For $G(\nu)<\infty$ use shrinking base
neighborhoods and near minimizers on successive tails of the
subsequence to obtain a recovery sequence. At infinite values
the upper bound is automatic. Applying the lower bound to convex
combinations of recovery sequences gives convexity of $G$.

For any continuous linear perturbation, compactness of $X$ and
the two bounds give convergence of the infima to the perturbed
minimum of $G$. In particular $G$ is proper by \eqref{eq:tilt}
with $f=0$. The perturbed minima of $F$ and $G$ agree for smooth
$f$, hence for continuous $f$ by uniform approximation. A lower
semicontinuous proper convex function on $X$ is determined by
these minima. To see this, extend it by $+\infty$ to the space
of finite signed measures with the weak topology induced by
$C(M)$. Its epigraph is closed and convex. Separation, or the
Fenchel--Moreau theorem, represents it as the supremum of its
continuous affine minorants, which are specified by the minima.
Thus $F=G$. Since every subsequence has such a further subsequence,
the full $\Gamma$-convergence follows. Equivalently a failure of
either bound would persist on a subsequence, for the upper bound
by using infima over a fixed neighborhood.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gamma}]
Each $\cF_h$ is convex by mixing feasible probabilities for the
same source. It is nonnegative since $L(x,-v)\ge V(x)\ge0$.
It is also lower semicontinuous. Uniform superlinear growth of
$L$ gives tightness and uniform integrability of first moments
for every sequence at bounded cost for fixed $h$. Thus the linear
constraints pass to limits, and the integral of $L$ is lower
semicontinuous. The same compactness gives attainment at finite
cost. The proposed limit $\cF$ is proper, convex and lower
semicontinuous by compactness of transport plans and continuity
of $a$ on $Z$ and of $d$.

For any $f\in C^\infty(M)$, Lemma~\ref{lem:min} and
Theorem~\ref{thm:pde} give
\begin{equation}\label{eq:tiltedlimit}
 \lim_{h\downarrow0}\min_\nu\left\{\cF_h(\nu)+\int f\,d\nu\right\}
    =\int_M\min_{z\in Z}\{\tau d(x,z)+(1-\tau)a(z)+f(z)\}\,d\mu(x) .
\end{equation}
At $\tau=0$ the integrand is the constant $m_f$, including when
some discounts vanish. For $\tau>0$ the uniform convergence of
$e_h/s_h$ allows the moving initial laws $\mu_h$.

The right side equals $\min_\nu\{\cF(\nu)+\int f\,d\nu\}$.
Indeed minimizing over couplings with first marginal $\mu$ and
second marginal on $Z$ gives the pointwise minimum in
\eqref{eq:tiltedlimit}. For a direct justification take a finite
net of $Z$ and send each $x$ to the first minimizing net point
in a fixed enumeration. These Borel plans have costs tending
to the integral by uniform continuity. The reverse bound holds
pointwise for every plan. Now apply Lemma~\ref{lem:tilts} along
arbitrary sequences of parameters.
\end{proof}

\begin{cor}[A direct lower bound]\label{cor:lower}
Let $\nu_h\to\nu$ and let $\pi_h$ obey \eqref{eq:constraint}
with base law $\nu_h$. If $\int L(x,-v)d\pi_h=O(s_h)$ then
$\nu(Z)=1$ and
\[
 \liminf_h s_h^{-1}\int L(x,-v)\,d\pi_h
       \ge (1-\tau)\int_Z a\,d\nu+
             \tau\sup_{\phi\ \mathrm{dominated}}\int\phi\,d(\mu-\nu).
\]
\end{cor}
\begin{proof}
The support assertion follows from $L\ge V$. For any $W$ from
Theorem~\ref{thm:jets} with $S=R$, use
$L(x,-v)\ge-DW(x)v-H(x,DW(x))\ge-DW(x)v$.
The balance constraint gives the lower bound
\[
     (1-\tau_h)\int\cD W\,d\nu_h+
                     \tau_h\int W\,d(\mu_h-\nu_h).
\]
Pass to the limit at fixed $W$, using $\cD W=a$ on $Z$.
Then approximate the chosen dominated function uniformly by
such $W$ and take the supremum.
\end{proof}

The supremum is $\cT_d(\mu,\nu)$ by transport duality. Indeed for
any feasible pair $\phi(x)+\psi(y)\le d(x,y)$ put
$\widetilde\phi=\inf_y(d(\cdot,y)-\psi(y))$. The triangle
inequality makes $\widetilde\phi$ dominated. Since
$\phi\le\widetilde\phi$ and $d(y,y)=0$ gives
$\psi\le-\widetilde\phi$, the feasible pair
$(\widetilde\phi,-\widetilde\phi)$ can only improve the objective. Thus the usual two-function dual reduces to this one
even for the directed cost.

\section{Fluctuations at stationarity}\label{sec:fluct}

Take probabilities $\pi_h$ on $TM$ satisfying the stationary
constraint
\begin{equation}\label{eq:statbal}
   \int (h\cD\psi+D\psi\,v)\,d\pi_h=0\qquad(\psi\in C^2(M)).
\end{equation}
Suppose their base laws $\nu_h$ converge weakly to a probability
$\nu$ on $Z$. Theorem~\ref{thm:gamma} gives the lower bound
$\liminf\int L(x,-v)/h\,d\pi_h\ge\int_Z a\,d\nu$. We ask what
equality forces at the scale of the fluctuations. Fix a $W$ from
Theorem~\ref{thm:jets} with $D^2W|_Z=R$.

At $z\in Z$ put $F=Q_z R_z+B_z$ and choose an orthogonal
complement $N$ of $\ker P_z$ for the auxiliary metric.
For the moment suppress the point $z$ in the notation. Denote the
projection to $N$ by $\Pi$. The induced map
$C_N=\Pi F|_N$ has eigenvalues with positive real parts by
Lemma~\ref{lem:max} and its proof, since it is the quotient map
by the kernel. Put $A_N=\Pi A\Pi^t$ on $N$. Let $Y_z$ be a
centered Gaussian in $N$ of covariance $\Sigma_N$ determined by
\begin{equation}\label{eq:ou}
       C_N\Sigma_N+\Sigma_N C_N^t=2A_N .
\end{equation}
If $N=\{0\}$, take $Y_z=0$. Intrinsically this defines a Gaussian
on $T_zM/\ker P_z$. All uses below of its lift to $T_z M$ are
unchanged by adding vectors of the kernel. The conditional laws
are Borel in $z$, for instance by using continuous frames locally
on each of the finitely many rank sets.

\begin{thm}[Stationary fluctuations]\label{thm:fluct}
Suppose \eqref{eq:statbal} holds and
\begin{equation}\label{eq:equality}
          \frac1h\int L(x,-v)\,d\pi_h\longrightarrow\int_Z a\,d\nu .
\end{equation}
Then the following joint convergence in law holds, with $x,v$
distributed according to $\pi_h$ on the left and $z$ distributed
according to $\nu$ on the right:
\begin{equation}\label{eq:fluct}
 \begin{split}
 \left(x,\frac{DV(x)}{\sqrt h},\frac{b(x)}{\sqrt h},
           \frac{DW(x)}{\sqrt h},\frac v{\sqrt h},\frac{V(x)}h\right)
 \quad\Longrightarrow\quad
 \left(z,P_zY_z,B_zY_z,R_zY_z,-F Y_z,\tfrac12 Y_z^t P_zY_z\right).
 \end{split}
\end{equation}
The scaled cost $L(x,-v)/h$ converges jointly to
$\tfrac12Y_z^t(P_z+R_z Q_z R_z)Y_z$, with convergence of its
expectation. In particular \eqref{eq:fluct} holds for the recovery
sequences at zero discount, provided their lifted costs converge.
\end{thm}

\subsection{Rescaling the first derivatives}

We give the proof in coordinates, testing locally over the base
of the tangent and cotangent bundles. Put
\[
  \ell_h=DV/\sqrt h,\quad \gamma_h=b/\sqrt h,\quad
  p_h=DW/\sqrt h,\quad c_h=V/h,\quad w_h=v/\sqrt h.
\]
The three entries $j_h=(\ell_h,\gamma_h,p_h)$ have bounded second
moments because their squared norms are at most $C c_h$, and
$V\le L(x,-v)$. For the Legendre defect write
\[
      D(x,v)=L(x,-v)+DW(x)v+H(x,DW(x))\ge0 .
\]
By \eqref{eq:statbal} and $\cD W=a$ on $Z$,
\begin{equation}\label{eq:gapzero}
  \int(D(x,v)-H(x,DW(x)))\,d\pi_h
         =\int L(x,-v)\,d\pi_h-h\int\cD W\,d\nu_h=o(h).
\end{equation}
Both summands in the integrand are nonnegative. On the compact
range of $DW$, strict positive definiteness of $L_{vv}$ on
bounded sets and uniform superlinearity give
\[
        D(x,v)\ge c\min\{|v+H_p(x,DW)|^2,|v+H_p(x,DW)|\}.
\]
It follows from \eqref{eq:gapzero}, by splitting at one and using
Cauchy--Schwarz, that
\begin{equation}\label{eq:feedback}
 \int\left|w_h+\frac{H_p(x,DW(x))}{\sqrt h}\right|d\pi_h=o(1).
\end{equation}
The second term has bounded second moment by \eqref{eq:hyp} and
\eqref{eq:grad}. Thus $w_h$ is uniformly integrable along any
sequence tending to zero. Taylor expansion, with the same moment
bounds, gives
\[
     w_h+\gamma_h+H_{pp}(x,0)p_h\longrightarrow0
                                             \quad\text{in }L^1 .
\]

All variables just introduced are tight. In any joint limiting
law write $(z,\ell,\gamma,p,c,w)$ for the corresponding variables,
so $w=-\gamma-Q_zp$. Expansion of $L(x,-v)$ about $b(x)$ as
in \eqref{eq:Lexp} gives joint convergence of $L(x,-v)/h$
along this subsequence to
\begin{equation}\label{eq:limcost}
                            c+\tfrac12 p^t Q_z p .
\end{equation}
For this assertion first restrict to bounded scaled variables
where Taylor errors tend to zero uniformly and then use tightness.
No convergence of second moments has yet been used.

For each fixed vector $u$, apply nonnegativity of $V$ and
\eqref{eq:hyp} at the coordinate point $x+\sqrt h\,u$.
Taylor expansion and passage to the limit show almost surely
that
\begin{equation}\label{eq:quadratic}
     c+\ell\cdot u+\tfrac12 u^t P_z u\ge0,\qquad
     |\gamma+B_z u|^2
               \le C\big(c+\ell\cdot u+\tfrac12 u^tP_z u\big).
\end{equation}
One may take a countable dense set of $u$ first. It follows
that $\ell$ belongs to the range of $P_z$. Write $y\in N$
for the unique vector with $P_z y=\ell$. Evaluating at $-y$ gives
\begin{equation}\label{eq:excess}
        e=c-\tfrac12 y^tP_z y\ge0,\qquad
                  |\gamma-B_z y|^2\le C e .
\end{equation}

\subsection{The conditional stationary equation}

At fixed $z$ let $T_z u=(P_z u,B_z u,R_z u)$. Disintegrate
the limiting law of $(z,j)$, $j=(\ell,\gamma,p)$, over $z$,
calling the conditional law $\rho_z$. We claim that for almost
every $z$,
\begin{equation}\label{eq:cond}
   \int\left[\tr(T_z A_z T_z^t D^2\varphi(j))
        -D\varphi(j)T_z(\gamma+Q_z p)\right]d\rho_z(j)=0
                   \quad(\varphi\in C^\infty_c).
\end{equation}

Only $C^1$ regularity is available for $J=(DV,b,DW)$ in a chart.
On compact subcharts mollify its components with an even kernel
at radius $\sqrt h$ to get $J^h$. Uniform continuity of $DJ$
and cancellation of the first kernel moment give
\[
  \|J^h-J\|_\infty=o(\sqrt h),\qquad
  \|DJ^h-DJ\|_\infty=o(1),\qquad
  \sqrt h\,\|D^2J^h\|_\infty=o(1).
\]
Use $\psi(x)=\chi(x)\varphi(J^h(x)/\sqrt h)$ in \eqref{eq:statbal}
with any smooth $\chi$ compactly supported in the subchart.
The principal second derivative of $\varphi$ contributes
$\chi\,\tr(DJ^h A (DJ^h)^t D^2\varphi)$. The terms with
$D^2J^h$ tend uniformly to zero. The surviving drift term is
$\chi D\varphi\,DJ^h w_h$. The derivatives of $\chi$ give
vanishing terms by the factor $\sqrt h$ or $h$ and the first
moment bound for $w_h$. Pass to the limit using uniform
integrability, $DJ(z)=T_z$ and $w=-\gamma-Q_zp$. This proves
\eqref{eq:cond} by localization and a countable dense collection
of test functions.

For each such $z$, write
\[
             \gamma_0=\gamma-B_z y,\qquad p_0=p-R_z y.
\]
Along increments of the form $T_z u$, the variable $y$ changes
by $\Pi u$ while $\gamma_0,p_0$ stay fixed, by \eqref{eq:ker}.
Thus we may disintegrate once more over $(\gamma_0,p_0)$.
Precisely, test \eqref{eq:cond} with products of a test in
$y$ and a test in the two offsets, using the linear extension
$y=(P_N)^{-1}\ell_N$ on the whole coordinate space.
These products can also be approximated by compactly supported
tests by radial cutoff, since the drift grows at most linearly
and the conditional first moments are finite. We find that for
almost every pair of offsets the conditional law of $y$ is
stationary for the operator
\[
       A_N:D_y^2-\big(C_N y+\Pi(\gamma_0+Q_zp_0)\big)\cdot D_y .
\]
This is an Ornstein--Uhlenbeck operator with stable drift matrix
$C_N$. Its only stationary probability is the Gaussian with
covariance \eqref{eq:ou} and mean
\[
                   m=-C_N^{-1}\Pi(\gamma_0+Q_zp_0).
\]
For example, after centering, test against exponentials with
a radial cutoff. The characteristic function along
$\xi_t=e^{-t C_N^t}\xi$ satisfies
$\frac{d}{dt}\widehat\rho(\xi_t)=(\xi_t^t A_N\xi_t)
\widehat\rho(\xi_t)$ and tends to one as $t\to\infty$.
Integration gives the Gaussian characteristic function. When
$N=\{0\}$ the conditional law is the point mass at zero.

\subsection{Equality removes the offsets}

From the Riccati equality,
\[
   R_z F+F^t R_z=P_z+R_z Q_z R_z .
\]
Restrict to $N$, use $R_z|_{\ker P_z}=0$, and pair with
\eqref{eq:ou} to obtain
\begin{equation}\label{eq:traceou}
    \tfrac12\tr\big((P_z+R_z Q_z R_z)|_N\,\Sigma_N\big)
           =\tr(A_z R_z)=a(z).
\end{equation}
The conditional expectation of \eqref{eq:limcost} given the base
point and the offsets is therefore
\[
 a(z)+\Ebb[e\mid z,\gamma_0,p_0]
       +\tfrac12 m^t P_z m+
          \tfrac12(p_0+R_z m)^t Q_z(p_0+R_z m).
\]
By nonnegativity and lower semicontinuity the expectation of the
limiting cost is at most the limit of the original expectations,
which is exactly $\int a\,d\nu$ by \eqref{eq:equality}.
Every extra term must vanish. We obtain $e=0$, $m=0$, $p_0=0$,
and $\gamma_0=0$ by \eqref{eq:excess}. This identifies every joint
subsequential limit as \eqref{eq:fluct} and proves convergence of
the cost expectations. It finishes the proof of
Theorem~\ref{thm:fluct}.

\begin{cor}[Motion on bounded time intervals]\label{cor:process}
Suppose $\pi_h=(\id,v_h)_\#\nu_h$ in Theorem~\ref{thm:fluct}
with smooth feedbacks $v_h$. Let $X^h$ be the stationary diffusion
of generator $h\cD+v_h\cdot D$. In local coordinates, for each
fixed $T$ the initial point and the process
\[
             S^h_t=(X^h_t-X^h_0)/\sqrt h,\qquad 0\le t\le T,
\]
converge jointly in law to $z$ and the solution of
\begin{equation}\label{eq:motion}
       dS_t=-F(Y_z+S_t)\,dt+\sqrt{2A_z}\,dB_t,\qquad S_0=0,
\end{equation}
where $B$ is independent of $(z,Y_z)$. In particular
$Y_z+\Pi S_t$ is a stationary Ornstein--Uhlenbeck process on $N$
conditionally on $z$.
\end{cor}
\begin{proof}
Local coordinates are used with a partition in the initial point,
stopping on exit from a larger chart. By stationarity and the
first moment bound for $v_h/\sqrt h$, the integrated scaled drift
on $[0,T]$ is bounded in expected total variation. The scaled
noise has bounded second moment in supremum by the martingale
maximal inequality. Thus $\sup_{t\le T}|S_t^h|$ is bounded in
probability, and the stopping probability tends to zero for
initial points weighted inside the smaller chart.

By \eqref{eq:feedback} and stationarity, the integrated scaled
drift may be replaced, up to $o(1)$ in expected uniform norm, by
the integral of $-H_p(X^h,DW(X^h))/\sqrt h$. The derivative
of the $C^1$ field $x\mapsto H_p(x,DW(x))$ at $z$ is $F$.
Its Taylor expansion about $X^h_0$ therefore gives a constant term
converging in law to $-F Y_z$ by \eqref{eq:fluct}, a linear term
with coefficient converging jointly to $-F$, and a remainder
tending to zero in probability uniformly on $[0,T]$. Replace
the noise matrix by its initial value, with vanishing error by
continuity and the maximal inequality. The noise driver may be
chosen independent of the initial state. The integral equation
with frozen coefficients depends continuously on these initial
data and the Brownian path, by Gronwall's inequality. This proves
\eqref{eq:motion} in the uniform path topology. Projection gives
the stated stationary process by \eqref{eq:ou}.
\end{proof}

\begin{cor}[Gibbs momentum and energy]\label{cor:gibbs}
Take $H=|p|^2-V$ on the flat torus and $\cD=\Delta$ with
$0\le\tau<1$ in \eqref{eq:scaling}. For the solutions of
\eqref{eq:main} put
\[
            d\nu_h=\frac{e^{-2u_h/h}\,dx}{\int_M e^{-2u_h/h}\,dx}.
\]
Along any subsequence with $\nu_h\to\nu$ weakly, $\nu$ is supported
on the minimizers of $(1-\tau)a+f$ on $Z$. With $x$ distributed
according to $\nu_h$ one has the joint limit
\begin{equation}\label{eq:gibbs}
        (x,Du_h(x)/\sqrt h,V(x)/h)
                    \ \Longrightarrow\ (z,\xi_z,|\xi_z|^2),
   \qquad \xi_z\mid z\sim\mathcal N(0,R_z/2),\quad z\sim\nu.
\end{equation}
The two finite measures $h^{-1}|Du_h|^2\,d\nu_h$ and
$h^{-1}V\,d\nu_h$ converge weakly along the same subsequence to
the same measure $\tfrac12 a\,d\nu$.
\end{cor}
\begin{proof}
These laws are stationary for $h\Delta-2Du_h\cdot D$, and the
Legendre inequality is an equality at this feedback. Hence
\begin{equation}\label{eq:gibbscost}
   \int\frac{V+|Du_h|^2}{h}\,d\nu_h
                =\frac{1}{1-\tau_h}\int(e_h/s_h-f)\,d\nu_h.
\end{equation}
The right side is bounded, so $\nu(Z)=1$. Moreover
$\int e_h/s_h\,d\nu_h\to\min_Z((1-\tau)a+f)$. For $\tau=0$
this follows from Theorem~\ref{thm:pde}. For $\tau>0$ the
solutions converge uniformly to $U_f$, the Gibbs laws concentrate
on its minima by comparing exponentials on fixed neighborhoods,
and $\tau\min U_f=\min_Z((1-\tau)a+f)$.
The limit in \eqref{eq:gibbscost} is thus at most $\int a\,d\nu$.
The stationary lower bound in Corollary~\ref{cor:lower} gives
the reverse inequality. This forces the asserted support and
\eqref{eq:equality}.

Here $P_z=2R_z^2$, $F=2R_z$ and $\Sigma_N=(2R_z|_N)^{-1}$
on the positive subspace. Apply \eqref{eq:fluct} at $v=-2Du_h$.
Then $\xi_z=R_zY_z$ has covariance $R_z/2$, and the potential
limit is $|\xi_z|^2$. Both nonnegative energy terms are uniformly
integrable along the subsequence because their sum converges in
law with convergence of its finite expectation. This yields
the two measure limits.
\end{proof}

\begin{cor}[A logarithmic condition]\label{cor:log}
For the same mechanical Hamiltonian and Laplacian replace the
right side of \eqref{eq:main} by $h f$ and assume only
$\lambda|\log h|\to0$. Then the conclusions of
Corollary~\ref{cor:gibbs} hold with support in the minimizers
of $a+f$, including for $h=o(\lambda)$.
\end{cor}
\begin{proof}
The elliptic bounds apply to the uniformly bounded smooth family
of tilts $(h/s_h)f$. The stationary tests at a fixed equilibrium
and \eqref{eq:uppertest} give
$\limsup\min_M e_h/h\le\min_Z(a+f)$.
By the uniform gradient bound, the integral of
$\exp(-2(u_h-\min u_h)/h)$ is at least $c h^{\dim M}$, using a
ball of radius $h$ at a minimum. Integrating the resulting tail
bound $\nu_h\{u_h-\min u_h>t\}\le\min(1,C h^{-\dim M}e^{-2t/h})$
yields
\[
             \int(u_h-\min u_h)\,d\nu_h\le C h(1+|\log h|).
\]
Thus $\int e_h/h\,d\nu_h=\min e_h/h+o(1)$. By stationarity
\[
       \limsup_h\int\left(\frac{V+|Du_h|^2}{h}+f\right)d\nu_h
                                             \le\min_Z(a+f).
\]
The lower bound of Corollary~\ref{cor:lower} at zero discount
forces equality along each convergent subsequence of the Gibbs
laws and gives the support conclusion. Apply
Theorem~\ref{thm:fluct} as before.
\end{proof}

The law in \eqref{eq:gibbs} describes the momentum even when the
position distribution has no single spatial scale near its limiting
support. A direction in the kernel of $P_z$ contributes zero to
this momentum law. The motion in \eqref{eq:motion} can still have
a Brownian component in such a direction.

\section{Consequences and examples}\label{sec:consequences}

\subsection{A population law with interactions}

The occupation limit can be used without choosing individual
equilibrium points. We give one application to stationary mean
field games. For related vanishing discount questions in first-order
games see \cite{GMT}. Here we scale the running interaction by
$h+\lambda$ and allow the two parameters to vanish simultaneously.

Let $F:M\times\cP(M)\to\R$ be continuous. Define a response to a
law $m$ by minimizing
\begin{equation}\label{eq:game}
                       \cF_h(\nu)+\int_M F(x,m)\,d\nu(x)
\end{equation}
over $\nu\in\cP(M)$. A population equilibrium $m_h$ is a response
to itself. When $m\mapsto F(\cdot,m)$ is continuous into $C^2(M)$
with smooth values, the equilibrium equations at small $h$ are
\eqref{eq:main} with $f=F(\cdot,m_h)$ together with
\begin{equation}\label{eq:population}
 \int_M\big(h\cD\psi-D\psi\,H_p(x,Du_h)\big)\,dm_h
                  =\lambda\int_M\psi\,d(m_h-\mu_h).
\end{equation}
Indeed, by attainment and Lemma~\ref{lem:min}, the response
must use equality in the Legendre inequality almost surely, which
determines the feedback. Conversely the feedback and
\eqref{eq:population} give equality. The bounds for small $h$
in Lemma~\ref{lem:elliptic} can be chosen uniformly over this
compact family of perturbations.

\begin{thm}[Static limit of equilibria]\label{thm:game}
Equilibria for \eqref{eq:game} exist. Every weak limit $m$ of
these laws is supported on $Z$ and is the second marginal of a plan
with first marginal $\mu$ supported on
\begin{equation}\label{eq:assignment}
 \left\{(x,z)\in M\times Z:
 z\in\mathop{\rm argmin}_{y\in Z}
             \big(\tau d(x,y)+(1-\tau)a(y)+F(y,m)\big)\right\}.
\end{equation}
If
\begin{equation}\label{eq:monotone}
     \int_Z\big(F(z,m)-F(z,m')\big)\,d(m-m')(z)>0
                \quad (m\ne m',\ m,m'\in\cP(Z)),
\end{equation}
this limiting assignment has a unique population law and the
entire family converges to it. Under the smoothness assumed for
\eqref{eq:population}, for $\tau>0$ the value functions then
converge uniformly to \eqref{eq:selected} with $f=F(\cdot,m)$.
\end{thm}
\begin{proof}
For fixed parameters the cost $\cF_h$ is proper lower semicontinuous
and convex on the compact space of probabilities. To see existence
directly, cover that space by finitely many neighborhoods on which
the change of the interaction, uniformly in $x$, is less than
$\epsilon$. Choose a response at each center and use a continuous
partition of unity to form a convex combination of these responses
depending on $m$. The resulting continuous map has a fixed point by
Brouwer's theorem on the finite-dimensional convex hull of the
chosen responses. By convexity the fixed point is within
$2\epsilon$ of the optimal cost against itself. Compactness,
lower semicontinuity and uniform continuity give an equilibrium
as $\epsilon\to0$.

Along $m_h\to m$, $F(\cdot,m_h)\to F(\cdot,m)$ uniformly.
The lower bound and recovery statement of Theorem~\ref{thm:gamma}
imply that $m$ minimizes $\cF(\nu)+\int F(\cdot,m)\,d\nu$.
This is equivalent to \eqref{eq:assignment} by the coupling
argument after \eqref{eq:tiltedlimit}. When $\tau=0$ any coupling
of $\mu$ to such a minimizing law works. For two minimizing fixed
points use each as competitor for the other and add the two
inequalities. The left side of \eqref{eq:monotone} is then
nonpositive. This proves uniqueness under that condition, hence
full convergence. For positive $\tau$ the difference between
solutions with perturbations $f_1,f_2$ is bounded in uniform norm
by $\tau_h^{-1}\|f_1-f_2\|_\infty$ by comparison. Apply
Theorem~\ref{thm:pde} at the limiting perturbation.
\end{proof}

Monotonicity here is needed only on the space of probabilities
on the zero set. For instance let $(\varphi_j)$ be smooth functions
separating probability laws by their integrals, and take positive
coefficients $c_j$ tending to zero sufficiently fast that
\[
           F(x,m)=\sum_{j\ge1}c_j\varphi_j(x)
                                  \int\varphi_j\,dm
\]
converges with all derivatives in $x$ uniformly in $m$. The left
side of \eqref{eq:monotone} is a sum of squares. One may add a
continuous interaction vanishing for $x\in Z$ without changing
the limiting population law.

\subsection{Mechanical and magnetic examples}

For $H(x,p)=|p|^2-V(x)$ on the flat torus, $L(x,-v)=|v|^2/4+V(x)$.
The arithmetic-geometric mean inequality gives $d\ge d_V$ in
the notation of the first page. Conversely traverse a rectifiable
curve at speed $2\sqrt{V+\eta}$ in arclength coordinates. Its
cost per unit length is at most $\sqrt{V+\eta}$. Let $\eta\to0$
and take the infimum. Thus $d=d_V$. The Riccati solution is
$R_z=\sqrt{P_z/2}$, so for $\cD=\Delta$, $f=0$ and $\lambda=h$,
\eqref{eq:selected} is exactly the formula on the first page.
All these statements hold intrinsically for the squared dual
norm and Laplacian of a fixed Riemannian metric, with the
corresponding trace and arclength.

\begin{cor}[Sharpness of twice differentiable interpolation]\label{cor:cusp}
Even for a real analytic mechanical Hamiltonian on $\T^2$, the
maximal Hessian field of Lemma~\ref{lem:max} can be attained by
a $C^2$ strict off-$Z$ subsolution and by no $C^3$ function.
\end{cor}
\begin{proof}
Take $V(x,y)=\sin^2(\pi x)\sin^2(\pi y)$ and $H=|p|^2-V$.
The two zero circles meet at the origin. On the first one,
\[
               R_{(0,y)}=\begin{pmatrix}
                    \pi|\sin(\pi y)|&0\\0&0
                  \end{pmatrix},
\]
and on the second one interchange the coordinates. The rank
drops at the crossing. Theorem~\ref{thm:jets} with zero trace
gives the claimed realization. For a $C^3$ function,
$\partial_{xx}W(0,y)$ must be $C^1$ in $y$, which is impossible
for this field. In the equal discount problem the selected value
is $d_V(x,Z)$, since the two circles have zero internal travel
cost and the curvature term vanishes at their intersection.
\end{proof}

\begin{cor}[No uniform regularity scale for the maximal Hessian]
For each positive modulus $\omega(r)\to0$ as $r\downarrow0$, there
is a nonnegative $C^2$ potential on the circle for which no
realization of the maximal Hessian has second derivative with
modulus $O(\omega)$, even locally at a particular zero.
One potential rules out all positive H\"older exponents at once.
\end{cor}
\begin{proof}
In a coordinate interval about zero set $x_j=2^{-j}$,
$r_j=x_j/8$, $a_j=1/j+\sqrt{\omega(x_j)}$ for $j\ge3$.
Choose a smooth nonnegative cutoff $\chi$ supported in $(-1,1)$,
equal to one near zero. Extend by zero the function
\[
 V(x)=\sum_{j\ge3} a_j^2 (x-x_j)^2
                  \chi\big((x-x_j)/r_j\big).
\]
The support intervals are disjoint. On the $j$th interval the
derivatives of orders $k=0,1,2$ are bounded by
$C a_j^2 r_j^{2-k}$. Since $|x|\asymp r_j$ there, the first two
difference quotients at the origin vanish successively and the
second derivative is continuous there. Thus $V''(0)=0$ while
$V''(x_j)=2a_j^2$. For $H=p^2-V$ the maximal Hessian takes values
$0$ and $a_j$ at these respective zeros. Theorem~\ref{thm:jets}
realizes it with zero trace. Every realization has the same
increments, and $a_j/\omega(x_j)\to\infty$ while
$a_j/x_j^\beta\to\infty$ for every $\beta>0$.
\end{proof}

For a magnetic shift consider
\[
                 H(x,p)=\tfrac12|p-\omega(x)|^2-U(x)
\]
on a closed Riemannian manifold. Suppose $U\ge0$ has zeros,
the data are $C^2$, and $|\omega|^2\le2(1-\delta)U$ with
$\delta>0$. Then $V=U-|\omega|^2/2\ge\delta U$ and
$b=-\omega^\sharp$. The hypotheses hold without requiring the
one-form to be closed. The terms involving $B$ in
\eqref{eq:ineq} retain the first derivatives of this shift.

More generally, if $H(x,D\psi+p)$ satisfies \eqref{eq:hyp}
for a smooth function $\psi$, apply the results to $u_h-\psi$.
The perturbation becomes
$f-\tau_h\psi+(1-\tau_h)\cD\psi$.
In Theorem~\ref{thm:pde} use its limit in \eqref{eq:selected}
and in the definition of $Z_f$. All the estimates and contact
arguments apply to this smoothly converging family. At zero
discount the constant is unchanged.

\subsection{Recovering the maximal Hessian from critical values}
Suppose $Z$ is known. For a diffusion with principal tensor $A$ denote the limit of $e_h/h$ at $\lambda=0$ with smooth tilt $f$ by $m_A(f)$. For every $z\in Z$,
\[
 \tr(A_zR_z)=\sup_{f\in C^\infty(M)}(m_A(f)-f(z)).
\]
Indeed the minimum formula in Theorem~\ref{thm:pde} gives the upper bound. Choose a smooth nonnegative function $g$ vanishing only at $z$, using squared coordinate distance near $z$ and a positive constant outside the chart, with a smooth cutoff between them. For $f=jg$, every minimizer $z_j$ tends to $z$ by compactness, since $jg(z_j)\le a(z)-a(z_j)$. Thus $a(z_j)\le m_A(jg)\le a(z)$ gives the reverse inequality by continuity. In particular these scalar measurements determine the entire maximal Hessian, even where its rank changes. For a tangent vector $v$ at $z$ extend it to a smooth vector field $X$ using a cutoff. Subtract the reconstructed values for $A+X\otimes X$ and $A$ to recover $R_z(v,v)$, then polarize. This uses separate fixed tilts before taking the supremum and requires no uniform small-noise estimate in $j$.

\subsection{A first variation and a transport problem}

With $\lambda=0$ let $k_h$ denote the constant in
$H(x,Du_h)-h\cD u_h=k_h$ and $k_0=0$. Then
\[
                 \lim_{h\downarrow0}\frac{k_h-k_0}{h}
                                   =-\min_Z a .
\]
This sign follows from the convention $k_h=-e_h$ at $f=0$.
If $a$ vanishes everywhere on $Z$, then at positive $\tau$ and
zero tilt the selected limit is the directed distance to $Z$.
In this case \eqref{eq:gamma} reduces to $\tau\cT_d(\mu,\nu)$
for target laws on $Z$. In particular the first-order cost can
still distinguish such laws through the source and the action
geometry even when all local curvatures vanish.

\smallhead{Verification}
The accompanying Lean file checks selected rational scalar identities for the saddle, maximality and Lyapunov arguments. The numerical script tests matrix identities. The analytic proofs are written arguments.

\smallhead{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this work and its formal verification.


\begin{thebibliography}{9}
\small
\bibitem{Bernard11} P. Bernard.
\emph{Existence of $C^{1,1}$ critical sub-solutions of the
Hamilton-Jacobi equation on compact manifolds}. \arx{math/0512018}.
\bibitem{BernardSmooth} P. Bernard.
\emph{Smooth critical sub-solutions of the Hamilton-Jacobi equation}.
\arx{math/0512017}.
\bibitem{GMT} D. A. Gomes, H. Mitake and K. Terai.
\emph{The selection problem for some first-order stationary mean-field games}.
\arx{1908.06485}.
\bibitem{ISM} R. Iturriaga and H. S\'anchez Morgado.
\emph{Vanishing discount and viscosity of Hamilton-Jacobi equations}.
\arx{2612.43529}.
\bibitem{LTY} Z. Liu, H. V. Tran and Y. Yu.
\emph{Nonexistence of vanishing-viscosity limits for mechanical
Hamiltonian ergodic problems}. \arx{2605.10478}.
\bibitem{MNT} H. Mitake, P. Ni and H. V. Tran.
\emph{Vanishing discount and viscosity selection problems for mechanical
Hamilton--Jacobi equations}. \arx{2609.24009}.
See \href{https://arxiv.org/pdf/2609.24009\#page=18}{Remark 4(i)}.
\bibitem{WZ} Z. Wang and J. Zhang.
\emph{On the vanishing viscosity limit of Hamilton-Jacobi equations with
nearly optimal discount}. \arx{2509.17402}.
\bibitem{continuum} A. Younso (project director) and OpenAI Codex.
\emph{Every Continuum as a Hamilton--Jacobi Limit Set for One Near-Flat Metric}.
\href{https://aixiv.science/abs/aixiv.261231.000028}{aiXiv 261231.000028} (2026).
\end{thebibliography}
\end{document}